\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\input{glyphtounicode}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newenvironment{proof}[1][Proof]{\par\smallskip\noindent\textit{#1.}\ }
  {\unskip\nobreak\hfill\(\square\)\par\smallskip}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,dx}
\newcommand{\E}{\mathbb E}

\title{Single-logarithmic complexity and sharp asymptotic\\certificate bounds for GreedyBox}
\author{Yin Haining}
\date{January 3, 2027\\Preprint R2}
\hypersetup{pdftitle={Single-logarithmic complexity and sharp asymptotic certificate bounds for GreedyBox},pdfauthor={Yin Haining}}
\pdfglyphtounicode{parenleftbig}{0028 FE01}
\pdfglyphtounicode{parenrightbig}{0029 FE01}
\pdfglyphtounicode{parenleftbigg}{0028 FE03}
\pdfglyphtounicode{parenrightbigg}{0029 FE03}
\pdfglyphtounicode{summationtext}{2211 FE01}
\pdfglyphtounicode{summationdisplay}{2211 FE02}
\pdfglyphtounicode{mapsto}{21A6}
\pdfglyphtounicode{integraldisplay}{222B FE02}
\pdfglyphtounicode{integraltext}{222B FE01}
\pdfglyphtounicode{braceleftBigg}{007B FE04}
\pdfglyphtounicode{bracerightBigg}{007D FE04}
\begin{document}
\maketitle
\begin{abstract}
GreedyBox adaptively samples a monotone function by splitting an interval of
largest error certificate computed from its endpoints. For the original algorithm and
free-box benchmark, we prove a single-logarithmic instance bound under any
probability measure. Its logarithmic order is necessary even for one fixed
step function. For Lebesgue measure we determine the asymptotic free-box
cost and bound the greedy certificate by an explicit sharp factor for every
bounded monotone input, including jumps and singular continuous parts.
When $p=1$ and the absolutely continuous part is nonzero, the asymptotic
stopping leaf count is at most $9/8$ times the free-box count. The proofs
separate the treatment of endpoint values, free-cover infima, and
zero-derivative inputs.
\end{abstract}

\section{Model and results}
Let $p\ge1$ be fixed and real, let $f:[0,1]\to[0,1]$ be nondecreasing,
and let $\mu$ be a probability measure on $[0,1]$. For $I=[a,b]$ put
\[
 H(I)=f(b)-f(a),\qquad e(I)=\mu((a,b))H(I)^p.
\]
GreedyBox~\cite{ggm} initially queries $0$ and $1$. At every step it
selects a leaf of largest cost and queries a conditional median of $\mu$
on its open interval. Each child open interval has at most half the
parent open mass. Ties and legal median choices are arbitrary. If
$\mathcal P_t$ has $t$ leaves, define
\begin{equation}\label{eq:stop}
 E_t=\sum_{I\in\mathcal P_t}e(I),\qquad
 \tau_\eps=\min\{t\ge1:E_t\le\eps^p\}.
\end{equation}
The number of queried points at stopping is $\tau_\eps+1$. A leaf of
zero cost need not be split before stopping. Endpoint atoms cause no
error because their function values have already been queried.

A free $n$-box cover consists of $0=x_0<\cdots<x_n=1$ and vertical
intervals $[l_i,u_i]$ containing $f(x)$ for every $x\in(x_{i-1},x_i)$.
Its cost is $\sum_i\mu((x_{i-1},x_i))(u_i-l_i)^p$. As in
\cite[Section 1.2]{ggm}, $N_p(f,\eps)$ is the smallest positive
integer for which an actual cover of cost at most $\eps^p$ exists.
The finite partition endpoints are exempted from this definition.
In particular, $N_p$ is not defined by assuming that a fixed-cardinality
cost infimum is attained. Vertical subdivision of the value range shows
that feasible covers exist for every $\eps>0$.

\begin{theorem}[Single logarithm]\label{thm:log}
For every such $f,\mu,p$ and $0<\eps\le1$,
\begin{equation}\label{eq:log}
 \tau_\eps\le1+10N_p(f,\eps)
       \left\lceil\log_2(4/\eps^p)\right\rceil.
\end{equation}
The logarithmic order cannot be removed uniformly over this class,
even with Lebesgue measure and a fixed step function.
\end{theorem}

For the remaining results let $\mu$ be Lebesgue measure. The algorithm
then splits at midpoints. Write
\[
 q=p+1,\qquad \beta=\frac p{p+1},\qquad g=f'
 \quad\hbox{a.e.},\qquad S=\int_0^1g^\beta\dd.
\]
Here and below $E_t$ denotes the same greedy sequence continued without
a tolerance stopping rule. For constant $f$, continue by arbitrary
midpoint splits, so that $E_t=0$. Define the free-cover infimum
\[
 C^*_{n,p}(f)=\inf\left\{\sum_{i=1}^n(x_i-x_{i-1})(u_i-l_i)^p:
             \text{free $n$-box covers of }f\right\}.
\]
\begin{theorem}[Sharp asymptotic certificate factor]\label{thm:asym}
For every nondecreasing $f:[0,1]\to[0,1]$ and every real $p\ge1$,
\begin{align}
 \lim_{n\to\infty}n^p C^*_{n,p}(f)&=S^{p+1},\label{eq:free}\\
 S^{p+1}\le\liminf_{t\to\infty}t^pE_t
 &\le\limsup_{t\to\infty}t^pE_t\le K_p^pS^{p+1},\label{eq:asym}
\end{align}
where
\begin{equation}\label{eq:kp}
 K_p^p=\max_{0\le z\le1}(1+z)^p
             [1-(1-2^{-p})z].
\end{equation}
If $S>0$, then
\begin{equation}\label{eq:ratio}
 1\le\liminf_{\eps\downarrow0}\frac{\tau_\eps}{N_p(f,\eps)}
 \le\limsup_{\eps\downarrow0}\frac{\tau_\eps}{N_p(f,\eps)}\le K_p.
\end{equation}
The upper constants in \eqref{eq:asym} and \eqref{eq:ratio} are sharp,
and $K_1=9/8$. If $S=0$, then $t^pE_t\to0$ and
$\eps\tau_\eps\to0$; no bounded stopping ratio is asserted.
\end{theorem}

Theorem~\ref{thm:log} improves the double-logarithmic instance bound
of \cite[Theorem 2]{ggm} while retaining its algorithm, certificate,
measure class, and free-cover benchmark. Theorem~\ref{thm:asym}
concerns certificates, not an asserted sharp ratio for the actual
interpolation error. Selection by the largest box goes back to earlier
monotone quadrature work, including Novak~\cite{novak}; it is not a new
algorithm here. General near-best tree approximation is developed in
Binev's work and in Binev--Fierro--Veeser~\cite{binev,bfv}; their
modified marking framework is distinct from the raw largest-leaf
rule with uniform strict contraction used below. Tilli--Zucco's
interval partition theorem~\cite[Theorem 3.6]{tz} supplies a
free-layout baseline on regular inputs. We include a self-contained
free-cover limit for the endpoint conventions and singular inputs
needed here, without treating the free optimal density as an
independent novelty claim. The central asymptotic conclusion is the
sharp bound for the actual greedy partitions at all times and under
arbitrary ties. We do not claim that the
algebraic constant $9/8$ or the underlying convex-moment inequality is
new. Sampling phase classifications are outside this paper.

\section{The single-logarithmic bound}
\subsection{A fixed-tree comparison}
\begin{lemma}\label{lem:tree}
In a fixed binary tree let each node have cost $e(v)\ge0$, and assume
\[
 \eta e(v)\le\Delta(v):=e(v)-\sum_{w\text{ child of }v}e(w)
                  \le\kappa e(v),\qquad 0<\eta\le\kappa\le1.
\]
After $n-1$ largest-leaf splits, the remaining cost $E(G)$ is at most
$(\kappa/\eta)E(T)$ for every ancestor-closed set $T$ of $n-1$ splits.
\end{lemma}
\begin{proof}
Let $G$ be the greedy split set. Node costs decrease along every branch.
If $u\in G\setminus T$ and $v\in T\setminus G$, at the moment $u$
was selected there was a current-leaf ancestor of $v$, of cost at least
$e(v)$. Hence $e(u)\ge e(v)$. Pair the equal-cardinality difference
sets to obtain
\[
 \sum_{v\in T\setminus G}\Delta(v)
    \le\frac\kappa\eta\sum_{u\in G\setminus T}\Delta(u).
\]
Below any leaf of $T$, nodes of $G\setminus T$ form a relatively
ancestor-closed split set. Their total cost decrease telescopes and
is at most that leaf's cost. Thus their total decrease is at most
$E(T)$. Finally
\[
 E(G)-E(T)=\sum_{T\setminus G}\Delta-\sum_{G\setminus T}\Delta
       \le(\kappa/\eta-1)E(T).
\]
\end{proof}

For a median split of $I$, write the two endpoint increments as $a,b$.
Then $a+b=H(I)$ and
\begin{equation}\label{eq:contract}
 e(I_L)+e(I_R)\le\frac{\mu(I^\circ)}2(a^p+b^p)\le\frac12e(I).
\end{equation}
This uses only $p\ge1$. An atom at the median disappears from both
child open masses and strengthens the estimate. Lemma~\ref{lem:tree}
therefore gives factor $2$ at the same leaf budget. If $\mu$ is
nonatomic, the two child masses equal half the parent mass, while
$a^p+b^p\ge2^{1-p}(a+b)^p$. One can then take
$\kappa=1-2^{-p}$ and obtain factor $2-2^{1-p}$. In particular, for
$p=1$ the greedy rule exactly minimizes the certificate over partitions
of the same fixed median tree at each leaf budget. This statement does
not allow replacement of median choices already made.

\subsection{From a free cover to a comparison tree}
Put $N=N_p(f,\eps)$ and choose an actual feasible $N$-box cover.
For one box on $(a,b)$ of height $H=u-l>0$, set
\[
 c_j=\inf\bigl(\{x\in(a,b):f(x)>l+jH/4\}\cup\{b\}\bigr),
                  \qquad j=1,2,3.
\]
Retain the distinct interior cuts together with $a,b$. For $x<c_j$
the function is at most the indicated level, whereas for $x>c_j$
it is above that level, by monotonicity and the infimum property.
Consequently each remaining open interval lies within one vertical
band of height $H/4$. A jump can identify several cuts, but no retained
open interval crosses that jump. Discarded endpoint cuts cause no
problem because the old box did not constrain endpoint values.
A height-zero box is left unchanged.

This constructs $m\le4N$ boxes of total cost at most
$\eps^p/4^p\le\eps^p/4$. Let $D$ be all their $m+1$ boundaries,
including $0,1$, and put $L=\lceil\log_2(4/\eps^p)\rceil$. In the
fixed median tree split precisely the positive-cost nodes whose
closures meet $D$ and whose depth is less than $L$. At each depth a
point of $D$ belongs to at most two interval closures. Hence the
resulting partition $P$ has
\begin{equation}\label{eq:budget}
 n\le1+2(m+1)L\le1+10NL
\end{equation}
leaves. A leaf not touching $D$ has both endpoints strictly inside
one refined free box. The sum of these good-leaf costs is at most
$\eps^p/4$. Every other positive-cost leaf has depth $L$ and open
mass at most $2^{-L}$. The endpoint increments of all leaves telescope
to $f(1)-f(0)\le1$, so their $p$th powers sum to at most $1$. The bad
leaves therefore cost at most $2^{-L}\le\eps^p/4$. We have proved
$E(P)\le\eps^p/2$.

For completeness, the fixed tree can be chosen without prescience:
run the actual algorithm to the integer budget $1+10NL$ unless it has
already stopped, retain its finite median history, and complete each
unvisited positive-cost node with any legal median. Construct $P$
in that completed tree and compare its $n$ leaves with the actual
$n$-leaf prefix. Lemma~\ref{lem:tree} yields $E_n\le\eps^p$.
Zero-cost formal padding is harmless in the comparison and entails
no call to a conditional law of zero mass. This proves
Theorem~\ref{thm:log}. It covers constant functions, endpoint-only
measures, and early termination. If $\eps=1$, the algorithm already
stops at one leaf.

\subsection{Necessity of a logarithm}
Take Lebesgue measure and fix a nondyadic $c\in(0,1)$. For
$f(x)=\mathbf1_{\{x\ge c\}}$, a free cut at $c$ gives two zero-height
boxes, so $N_p(f,\eps)\le2$. There is exactly one positive-cost
dyadic leaf, and each split halves its width without changing its
height. Thus
\[
 E_t=2^{-(t-1)},\qquad
 \tau_\eps=1+\left\lceil p\log_2(1/\eps)\right\rceil.
\]
The logarithmic order is sharp; the coefficient $10$ in
\eqref{eq:log} is not asserted optimal.

\section{Dyadic estimates for arbitrary monotone inputs}
Throughout this section the measure is Lebesgue. Put $V=f(1)-f(0)$.
For a dyadic node $I$ define $g_I=H(I)/|I|$, and outside the countable
set of dyadic boundaries define
\[
 \mathcal M(x)=\sup_{I\ni x}g_I.
\]
First-crossing nodes for $g_I>A$ have pairwise disjoint interiors and
increments summing to at most $V$. Therefore
\begin{equation}\label{eq:maximal}
 |\{\mathcal M>A\}|\le\min(1,V/A),\qquad
                      \mathcal M^\beta\in L^1(0,1).
\end{equation}
At almost every $x$, monotone differentiability gives
$g_{I_d(x)}\to g(x)$ as the dyadic depth $d\to\infty$. Indeed,
the two endpoint errors in differentiability are $o(|I_d|)$, even
when $x$ approaches one endpoint relative to the other. No absolute
continuity assumption is needed.

Suppose first $V>0$. In any finite dyadic partition the increments
sum to $V$ and every width is positive, so $E_t>0$. Let
$A_t=\max_{I\in\mathcal P_t}e(I)$. It is positive and nonincreasing.
A node at depth $d$ costs at most $2^{-d}V^p$; above any fixed positive
threshold there are only finitely many nodes. Largest-leaf selection
must eventually remove all of them, and hence $A_t\to0$. Write
\[
 A_t=\lambda_t2^{-qk_t},\qquad1\le\lambda_t<2^q,
                         \qquad k_t\to\infty.
\]
For the current leaf $I$ at $x$, of depth $d$, set
\[
 w_t(x)=2^{d-k_t},\qquad h_t(x)=g_I^p/w_t(x)^p.
\]
For $t\ge2$ its parent was selected at a cost at least $A_t$, and
$e(I)\le A_t$. Rearranging gives
\begin{equation}\label{eq:parent}
 (g_I^p/\lambda_t)^{1/q}\le w_t
 \le2(g_{\mathrm{parent}(I)}^p/\lambda_t)^{1/q},
                 \qquad h_t\le\lambda_t w_t.
\end{equation}
Thus $w_t,h_t$ have an integrable bound that is a fixed multiple of
$\mathcal M^\beta$. The exact normalization is
\begin{equation}\label{eq:density}
 t=2^{k_t}\int w_t\dd,\qquad
 E_t=2^{-pk_t}\int h_t\dd.
\end{equation}
Here $\int_I2^d\dd=1$; by contrast $\int_Iw_t\dd=2^{-k_t}$.

If $g(x)>0$, the leaf depth tends to infinity; otherwise a fixed
positive-cost leaf would persist while $A_t\to0$. Both the leaf and
parent averages then tend to $g(x)$. If $g(x)=0$, the depth either
tends to infinity, in which case the upper bound in
\eqref{eq:parent} tends to zero, or is eventually fixed, in which
case $w_t\to0$ directly. In both cases $h_t\to0$ too. In particular,
if $S=0$, dominated convergence and \eqref{eq:density} give
$t^pE_t\to0$. Constant functions were excluded from this normalization
and satisfy this assertion directly.

\section{The sharp bound and the free-cover limit}
\subsection{A bounded moment problem}
Suppose $S>0$, and let $\rho$ have density $g^\beta/S$. On $g>0$
clip $w_t\lambda_t^{1/q}/g^\beta$ to $[1,2]$, obtaining $R_t$; on
$g=0$ put $R_t=1$. The distance to $[1,2]$ tends to zero almost
everywhere by \eqref{eq:parent}. Consequently
\begin{align*}
 w_t-\lambda_t^{-1/q}g^\beta R_t&\longrightarrow0,\\
 h_t-\lambda_t^{p/q}g^\beta R_t^{-p}&\longrightarrow0
\end{align*}
in $L^1$, using \eqref{eq:maximal} as domination and the preceding
zero-derivative argument. All powers of $\lambda_t$ here remain
bounded and bounded away from zero. Substitution into
\eqref{eq:density} yields
\begin{equation}\label{eq:moment}
 \frac{t^pE_t}{S^q}=(\E_\rho R_t)^p\E_\rho(R_t^{-p})+o(1).
\end{equation}
For $a=1-2^{-p}$, convexity gives
$r^{-p}\le1-a(r-1)$ on $[1,2]$. With
$z=\E_\rho R_t-1\in[0,1]$, the right side of \eqref{eq:moment}
is at most $(1+z)^p(1-az)+o(1)$. This proves the upper bound
in \eqref{eq:asym}. Differentiation shows that its maximizing point is
\[
 z_p=\frac{p-a}{a(p+1)}\in(0,1),
\]
and gives $K_1=9/8$.

For any free box on $I$, its height $H$ is at least
$\int_Ig\dd$, even though it need not include endpoint jumps.
Concavity and then finite-sum H\"older give
\[
 \int_I g^\beta\dd\le |I|^{1/q}H^\beta,\qquad
 S^q\le n^p\sum_{i=1}^n|I_i|H_i^p.
\]
This proves both required lower bounds, on taking the free infimum
or the actual greedy partition.

For sharpness let $f(x)=x$. Every depth is completed before the next
depth is split, regardless of ties. At $t=2^k+m$, $0\le m\le2^k$,
one has exactly
\begin{equation}\label{eq:affine}
 t^pE_t=(1+z)^p[(1-z)+2^{-p}z],\qquad z=m/2^k.
\end{equation}
Choosing $z\to z_p$ attains $K_p^p$.

\subsection{Upper bound for the free oracle}
Write $F(x)=\int_0^xg\,du$ and $f_s=f-F$. The inequality
$f(b)-f(a)\ge\int_a^bg\dd$ shows that $f_s$ is nondecreasing,
even for a pointwise representative not chosen right continuous;
its derivative is zero almost everywhere. Choose nonnegative
step functions $g_m\to g$ in $L^1$, and put
\[
 F_m(x)=\int_0^xg_m\,du,\qquad
 h_m(x)=f_s(x)+\int_0^x|g-g_m|\,du.
\]
Then $h_m$ is bounded and nondecreasing and
$\Delta f\le\Delta F_m+\Delta h_m$ on every interval.

Let $A_m=\int g_m^\beta\dd$. If $A_m>0$, allocate $n_1$
subintervals among the finitely many constant-slope pieces of $F_m$
so that the fraction for a piece of length $l_i$ and slope $c_i$
tends to $l_ic_i^\beta/A_m$. Leave at least one interval on every
zero-slope piece. Integer rounding uses only a bounded number of
intervals. The resulting endpoint certificate satisfies
\[
 n_1 E(F_m)^{1/p}\longrightarrow A_m^{q/p},
\]
by the direct cost formula
$\sum_i c_i^p l_i^{p+1}/n_i^p$. If $A_m=0$, $F_m$ is constant
and this conclusion holds with zero cost, without division by $A_m$.

The bound already proved for the greedy certificate applies to
$h_m$ as well: translate and scale any bounded monotone function to
$[0,1]$, or use its total variation in \eqref{eq:maximal}. Thus
\[
 \limsup_{n_2\to\infty}n_2 E_{n_2}(h_m)^{1/p}
       \le K_p\left(\int|g-g_m|^\beta\dd\right)^{q/p}.
\]
Constant $h_m$ is again handled directly. No free-oracle result
is used in this step, so there is no circularity.

Choose $n_1/n\to1-\delta$, $n_2/n\to\delta$, $0<\delta<1$,
with $n_1+n_2\le n$. The common refinement has at most $n$ leaves;
additional cuts, if required, cannot increase cost. Endpoint
increments, refinement monotonicity, and Minkowski's inequality give
\begin{align*}
 \limsup_{n\to\infty}n(C^*_{n,p}(f))^{1/p}
 &\le\frac{A_m^{q/p}}{1-\delta}
 +\frac{K_p}{\delta}
        \left(\int|g-g_m|^\beta\dd\right)^{q/p}.
\end{align*}
Since $|u^\beta-v^\beta|\le|u-v|^\beta$ and
$\int|g-g_m|^\beta\dd\le\|g-g_m\|_1^\beta$, first let
$m\to\infty$ with $\delta$ fixed and then let $\delta\downarrow0$.
The bound becomes $S^{q/p}$, proving \eqref{eq:free}, including $S=0$.
Endpoint certificates used in this construction are actual free
covers; removing endpoint constraints only makes the infimum smaller.

\subsection{Feasibility and stopping inversion}
Set $B=S^{q/p}$. Every actual tolerance-$\eps$ cover has
$\eps n\ge B$. Conversely, for any $\eta>0$,
\eqref{eq:free} gives $(C^*_{n,p})^{1/p}<(B+\eta)/n$ for all
sufficiently large $n$. Choose $n=\lceil(B+2\eta)/\eps\rceil$.
For small $\eps$, $C^*_{n,p}<\eps^p$, so an actual cover of cost
strictly less than $\eps^p$ exists by the definition of infimum.
This strict slack, rather than attainment, proves
\begin{equation}\label{eq:inverse}
 \eps N_p(f,\eps)\longrightarrow B.
\end{equation}
It also covers $B=0$.

Every stopped greedy partition is a free cover, hence
$N_p(f,\eps)\le\tau_\eps$. For nonconstant $f$, every fixed
$E_t$ is positive, so $\tau_\eps\to\infty$ as $\eps\downarrow0$;
finite stopping follows from \eqref{eq:asym}. The preceding time
has not stopped, and therefore
\[
 \eps\tau_\eps
 <\frac{\tau_\eps}{\tau_\eps-1}
          (\tau_\eps-1)E_{\tau_\eps-1}^{1/p}.
\]
It follows that $\limsup\eps\tau_\eps\le K_pB$, which combined
with \eqref{eq:inverse} proves \eqref{eq:ratio} for $S>0$ and
$\eps\tau_\eps\to0$ for $S=0$. For constant $f$, both stopping
and free-cover counts equal $1$. A nonconstant input may have a
finite zero-cost free cover, but never a finite zero-cost dyadic
endpoint certificate; the increments of the latter sum to $V>0$.

Finally for $f=x$, $C^*_{n,p}=n^{-p}$ and
$N_p(f,\eps)=\lceil1/\eps\rceil$. The costs strictly decrease
at each split. Taking $\eps=E_t^{1/p}$ along the sequence realizing
the maximum in \eqref{eq:affine} gives $\tau_\eps=t$ and stopping
ratio tending to $K_p$. This completes Theorem~\ref{thm:asym}.

\end{document}